\documentclass[11pt,a4paper]{article}
\usepackage{jheppub}
\usepackage{hyperref}
\usepackage{amsthm,mathtools,bm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\makeatletter
\renewcommand{\@fpheader}{}
\makeatother
\renewcommand{\afterLogoSpace}{}
\renewcommand{\afterProceedingsSpace}{\vskip 12pt}
\renewcommand{\afterTitleSpace}{\vskip 15pt}
\renewcommand{\afterRuleSpace}{\vskip 12pt}
\renewcommand{\afterAuthorSpace}{\vskip 15pt}
\renewcommand{\afterAffiliationSpace}{}
\renewcommand{\afterEmailSpace}{}
\renewcommand{\afterAbstractSpace}{\vskip 13pt}
\renewcommand{\afterKeywordsSpace}{\vskip 13pt}
\renewcommand{\afterTocRuleSpace}{\clearpage}
\toccontinuoustrue
\hypersetup{
  colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfborder={0 0 0},
  bookmarksdepth=2,
  pdftitle={Minimal denominators and additive limits of generalized Macdonald functions},
  pdfauthor={Wentao Zeng},
  pdfkeywords={generalized Macdonald functions, spectral denominators, Nekrasov factors, additive limits, generalized Jack polynomials}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}

\newcommand{\cV}{\mathcal V}
\newcommand{\emp}{\varnothing}

\DeclareMathOperator{\ad}{ad}

\allowdisplaybreaks[2]
\title{Minimal denominators and additive limits of\\generalized Macdonald functions}
\author{Wentao Zeng}
\newcommand{\CT}{\operatorname{CT}}

\newcommand{\Up}{\mathsf U}
\newcommand{\Dn}{\mathsf D}
\newcommand{\eps}{\varepsilon}

\newcommand{\bZ}{\boldsymbol z}

\newcommand{\kk}{\mathbb K}
\newcommand{\rr}{\mathcal R}

\newcommand{\mP}{\mathcal P}
\abstract{We determine the least spectral denominators of the monic generalized Macdonald functions and their dual basis at arbitrary level for algebraically independent $q,t$. At each spectral divisor we form a walk from the shifted partition boundaries. Its excursions below and above zero count the pole orders of the right column and the dual row, respectively. This gives an explicit cancellation formula for the Nekrasov product. After the plethystic substitution $X_\alpha\mapsto X_\alpha/(1-t)$ the ordinary Macdonald hooks supply exactly the additional factors needed over the integer Laurent ring. A triangular calculation at the Schur point proves sharpness. We show that the multiplicity of each spectral factor survives the additive limit and obtain a least denominator over the integer polynomial ring for the resulting generalized Jack functions.}
\begin{document}
\maketitle

\section{Introduction}

Which factors in the Nekrasov normalization of a generalized Macdonald function are needed to clear its poles? For two partitions $((1),\emp)$ the monic function depends only on the first alphabet, although the normalization contains $1-qu_1/(tu_2)$. For generic $q,t$ and equal spectral weights the label $((1),(2,1))$ gives a double pole of the right eigenvector and a regular dual row. The label $((2),(1,1))$ gives a simple pole on each side. The two rank-one projectors therefore have the same pole order. We seek the orders on each side separately and ask which of them survive the additive limit.

Let $q,t$ be independent, put $r=t/q$, and write $u_1,\ldots,u_L$ for the spectral parameters. The monic generalized Macdonald functions $G_T$ at generic parameters are indexed by $L$-tuples $T=(\lambda^1,\ldots,\lambda^L)$ of partitions~\cite{FOS,BCS}. In the normalization of section~2 the Hamiltonian and its box moments satisfy
\begin{equation}\label{1.1}
 H=H_1,\qquad H_pG_T=C_p(T)G_T,\qquad
 C_p(T)=\sum_{\alpha=1}^L\sum_{(i,j)\in\lambda^\alpha}
           (u_\alpha q^{j-i} r^{1-i})^p,\qquad p\ge1 .
\end{equation}
Rows and columns start at one. An eigenvector is monic in products of ordinary monic Macdonald functions. Its dual $G_T^\vee$ is a row of the inverse basis matrix. All operators act in a fixed homogeneous degree $n$.

The integral forms of Fukuda, Ohkubo and Shiraishi~\cite{FOS} contain a Nekrasov factor for each pair of layers. Mironov and Morozov~\cite{DenMM} emphasized the factorization of denominators in triangular expansions. At level two, a scalar specialization proposed by Kononov and Morozov~\cite{KM} and studied by Zenkevich~\cite{ZenTop} already exhibits the cancellations relevant here. We work in the full tensor product. A regular specialization can give a lower bound on a column's pole order. An upper bound must hold for every coordinate. The Kac determinant~\cite{FOS,KacO} measures the total order of a pairing of current bases, while the simple poles found in~\cite{GN} concern the vacuum-normalized toroidal $R$-matrix.

To bound the pole order of a single projector we study the action of the box moments when eigenvalues coincide. The calculation works for any number of disjoint pairs of indices $\alpha<\beta$ with
\begin{equation}\label{1.2}
 u_\beta/u_\alpha=q^a r^m,\qquad a,m\in\Z .
\end{equation}
The integers can vary between pairs. The first weight in each pair and all unpaired weights are independent over $\Q(q,t)$, up to a common rescaling. For the two partitions $\lambda,\mu$ in the pair mark the sites
\begin{equation}\label{1.3}
 \{\lambda_i-i:i\ge1\},\qquad \{\mu_i-i+a:i\ge1\}.
\end{equation}
Read the singly marked sites in decreasing order. Starting at $m$, go up by one for a mark of $\lambda$ and down by one for a mark of $\mu$. The walk ends at $m-a$. A complete excursion is the part between two consecutive visits to zero, including both steps incident to the two visits. A walk with at most one visit has no complete excursion.

\begin{theorem}\label{1}
Under \eqref{1.2}, let $b$ be the total number of complete excursions of a tuple $T$ over all the pairs. The generalized eigenspace of $H$ at $C_1(T)$ has dimension $2^b$. The algebra generated on it by the $H_p$ is the regular representation of
\begin{equation}\label{1.4}
 \kk[y_1,\ldots,y_b]/(y_1^2,\ldots,y_b^2),
\end{equation}
where $\kk$ is the field of the remaining parameters. After rescaling each generator, $H$ acts by multiplication by $C_1(T)+\sum_i y_i$. For $0\le j\le\lfloor b/2\rfloor$ it has
\begin{equation}\label{1.5}
 \binom bj-\binom b{j-1}\qquad\text{blocks of size}\qquad b+1-2j ,
\end{equation}
with $\binom b{-1}=0$. The ordinary eigenspace has dimension $\binom b{\lfloor b/2\rfloor}$ and the joint eigenspace of the moments has dimension one.
\end{theorem}

For the denominator problem we take all $u_\alpha$ to be variables and examine one divisor at a time. A least denominator is taken in the Laurent polynomial ring in these variables over $\Q(q,t)$, up to units. It is the least common multiple of the reduced denominators of the coordinates of one vector. Thus the answer does not depend on the choice of an ordinary tensor basis independent of the $u_\alpha$. Write $b_-(\lambda,\mu;a,m)$ and $b_+(\lambda,\mu;a,m)$ for the numbers of complete excursions strictly below and strictly above zero in their interiors.

\begin{theorem}\label{2}
For any level and tuple the pole orders at the generic point of \eqref{1.2} are $b_-$ for $G_T$, $b_+$ for $G_T^\vee$, and $b_-+b_+$ for the individual spectral projector. There are no other spectral poles. In particular the least denominator of $G_T$ is
\begin{equation}\label{1.6}
 \prod_{\alpha<\beta}\ \prod_{a,m\in\Z}
 (1-q^a r^m u_\alpha/u_\beta)^{b_-(\lambda^\alpha,\lambda^\beta;a,m)}.
\end{equation}
Only finitely many exponents are nonzero. Replacing $b_-$ by $b_+$ gives the answer for $G_T^\vee$.
\end{theorem}

For an explicit cancellation formula use the Nekrasov factor~\cite{FOS}
\begin{align}
 N_{\lambda\mu}(v)
 &=\prod_{(i,j)\in\lambda}(1-vq^{\lambda_i-j}t^{\mu'_j-i+1})
   \prod_{(i,j)\in\mu}(1-vq^{j-\mu_i-1}t^{i-\lambda'_j}),\notag\\
 k_B(\lambda,\mu)&=\max_{i\ge1}(\lambda_{i+B-1}-\mu_i),\qquad B\ge1 .
 \label{1.7}
\end{align}
The maximum is nonnegative since both partitions terminate. For $U=u_\beta/u_\alpha$ the factor of \eqref{1.6} from this pair is
\begin{equation}\label{1.8}
 \frac{N_{\lambda\mu}(q/(tU))}
      {\displaystyle\prod_{B\ge1}\prod_{A=1}^{k_B(\lambda,\mu)}
                    (1-q^A t^{-B}/U)} .
\end{equation}
Proposition~\ref{10} proves this formula. We also show in section~5 that the proposed two-layer specialization~\cite{KM,ZenTop} has exactly \eqref{1.8} as its reduced spectral denominator. Our proof of theorem~\ref{2} is independent of that specialization.

With $q=e^{\delta Q}$, $r=e^{\delta R}$ and $u_\alpha=e^{\delta x_\alpha}$, each factor of \eqref{1.6} gives a linear factor $x_\beta-x_\alpha-aQ-mR$ as $\delta$ tends to zero. Theorem~\ref{12} shows that its multiplicity is unchanged. To include the deformation parameters in the coefficient ring, we make the plethystic substitution $p_{\alpha,k}\mapsto p_{\alpha,k}/(1-t^k)$. Theorem~\ref{13} gives the least denominator over the integer Laurent ring in the monomial and Schur bases. In the additive case the corresponding substitution divides every mode by $Q+R$, and corollary~\ref{14} gives the least denominator over the integer polynomial ring.

The spectral denominator also tests regularity at intersections of divisors. At $u_\alpha=r^{\alpha-1}$ a nested tuple $\lambda^1\supseteq\cdots\supseteq\lambda^L$ represents a plane partition of height at most $L$~\cite{Zen,FJMM}. All its walks stay positive. The quotient selecting these tuples and its Schur limit were studied in~\cite{MacComp}. In the full tensor product the exact regularity criterion for a monic right vector at this simultaneous specialization is
\begin{equation}\label{1.9}
 \lambda^{\alpha+1}_{i+1}\le\lambda^\alpha_i+1
          \qquad(1\le\alpha<L,\ i\ge1).
\end{equation}
Related shifted inequalities occur in resonant Fock modules~\cite{FFJMM} and in the norm conditions for Burge pairs at minimal-model parameters~\cite{BF}. Here \eqref{1.9} tests the monic right vector in the full space with $q,t$ independent. Several ratios in this test can involve the same index.

The generalized Pieri rules~\cite{BCS} give regular matrices for the box moments in section~2. Higher commuting operators on the same generic eigenlines also arise from the Lax construction~\cite{Mickler}. In section~3 we use differences of the moments to bound the order of a projector by $b$. The right and dual triangular recursions at the Schur point in section~4 give lower bounds $b_-$ and $b_+$. Their sum attains the projector bound. Section~6 controls the two limiting parameters separately to prove sharpness in the additive case.

The companion manuscript~\cite{ResComp} treats arbitrary nonzero spectral weights with independent $q,t$ by divisibility conditions on faces of cubes and equivariant cohomology with supports. For disjoint pairs its modules give theorem~\ref{1}. The local lattices before specialization also recover the spectral orders in theorem~\ref{2}. We give an independent proof of both statements here, since the Schur recursions also control the additive degeneration. Section~7 treats the primes in the deformation parameters directly in the symmetric function bases. The companion manuscript studies integrality in the current bases.

\section{Regular operators and the spectral fibres}

\subsection{The box moments}

Put $s=t^{-1}$, so $qsr=1$. With $p_{\alpha,k}$ the $k$-th power sum in alphabet $\alpha$ and $\partial_{\alpha,k}$ its derivative, set
\begin{align}
 V_\alpha(z)&=\exp\left(\sum_{k\ge1}\frac{1-s^k}{k}z^k
   \left(p_{\alpha,k}+(1-r^k)\sum_{\beta<\alpha}p_{\beta,k}\right)\right)
   \exp\left(\sum_{k\ge1}(q^k-1)z^{-k}\partial_{\alpha,k}\right),
 \notag\\
 H&=\frac1{(1-q)(1-s)}
  \sum_{\alpha=1}^L u_\alpha(1-\CT_z V_\alpha(z)).
 \label{2.1}
\end{align}
This is the horizontal vertex convention of~\cite{BCS}, with $(q_1,q_2,q_3)=(s,q,r)$. In fixed degree the constant term is a finite sum. We use the products $P_T=\prod_\alpha P_{\lambda^\alpha}(X_\alpha;q,t)$ of ordinary monic Macdonald functions~\cite{Mac}. Terms transferring positive degree move it to earlier layers. The part preserving layer sizes is diagonal by the one-layer eigenvalue formula. The generic spectrum is simple since the $u_\alpha$ distinguish layers and $q,r$ distinguish the coordinates of a box. Thus $G_T$ is uniquely determined by \eqref{1.1} for $p=1$ and its expansion with coefficient one at $P_T$ and remaining terms strictly smaller in tail sizes. In this order all sums of sizes from any index to the last are weakly smaller, with at least one strict inequality.

\begin{lemma}\label{3}
The operators $H_p$ in \eqref{1.1} have polynomial entries in the $u_\alpha$ over $\Q(q,t)$ and commute at every specialization. For a coordinate of $G_T$ or $G_T^\vee$ the only possible spectral poles on the torus are of the form \eqref{1.2}. A denominator before reduction can be taken to be a product of Laurent monomials and binomials $1-M$ with $M$ a Laurent monomial in the parameters.
\end{lemma}

\begin{proof}
We give the construction of the moments since regularity at simultaneous collisions is needed. For a box $b=(i,j)$ in layer $\alpha$ put $\chi_b=q^{j-1}s^{i-1}$ and $x_b=u_\alpha\chi_b$. For a partition $\lambda$ let $A(\lambda),R(\lambda)$ be the addable and removable sets. Write
\[
 g(x)=\prod_{\tau\in\{q,s,r\}}\frac{1-\tau x}{1-\tau^{-1}x}.
\]
Cancellation of factors along rows gives
\begin{align}
 \Psi_\lambda(z)&=\frac{1-r/z}{1-1/z}\prod_{c\in\lambda}g(z/\chi_c)
 \notag\\
 &=\prod_{c\in A(\lambda)}\frac{1-r\chi_c/z}{1-\chi_c/z}
       \prod_{c\in R(\lambda)}\frac{1-r^{-1}\chi_c/z}{1-\chi_c/z}.
 \label{2.2}
\end{align}
Let $\psi_\lambda(b)$ denote the ordinary coefficient for adding $b$ by multiplication by $p_1$, and $\psi^*_{\lambda+b}(b)$ that for the reverse step by $\partial_{p_1}$. For
\[
 \Up=\sum_\alpha p_{\alpha,1},\qquad
 \Dn=\sum_\alpha r^{\alpha-1}\partial_{\alpha,1}
\]
the generalized Pieri rules~\cite{BCS} are
\begin{align}
 \Up G_T&=\sum_b A_b(T)G_{T+b},&
 A_b(T)&=\psi_{\lambda^\alpha}(b)\prod_{\beta>\alpha}
          \Psi_{\lambda^\beta}(x_b/u_\beta),\notag\\
 \Dn G_S&=\sum_b B_b(S-b)G_{S-b},&
 B_b(T)&=\psi^*_{\lambda^\alpha+b}(b)\prod_{\beta<\alpha}
          \Psi_{\lambda^\beta}(x_b/u_\beta).
 \label{2.3}
\end{align}
Only ordinary additions and removals occur. These formulas are used at independent weights.

Put $\Phi_T(z)=\prod_\alpha\Psi_{\lambda^\alpha}(z/u_\alpha)$. The residue of $\Phi_T(z)\,dz/z$ at an addable $x_b$ is $(1-r)A_b(T)B_b(T)$. Indeed in the layer of $b$ the addable factor gives $1-r$. For $h<i$ put $y=q^{\lambda_h-j+1}t^{i-h}$ with $\lambda=\lambda^\alpha$. The two row factors at $x_b$ are $(1-ry)/(1-y)$ and $(1-y/t)/(1-y/q)$. A missing corner in a run of equal rows cancels with its neighbour. Their product over $h<i$ is the ordinary Pieri coefficient $\psi_\lambda(b)$~\cite{Mac}. The transposed calculation with $q,s$ interchanged gives $\psi^*_{\lambda+b}(b)$ for the other side. The other layers give the remaining factors in \eqref{2.3}. At a removable $x_b$ the residue is $-(1-r)A_b(T-b)B_b(T-b)$ since $g(1)=-1$.

In the commutator $[\Dn,(\ad H)^p\Up]$ the off-diagonal entries vanish. For any distinct input and output there is at most one added box and one removed box giving the transition. Each order acquires the same multiplier $x_b^p$ for the added box and the difference vanishes by $[\Dn,\Up]=\sum_\alpha r^{\alpha-1}$. Partial fractions at infinity now give
\begin{equation}\label{2.4}
 (1-r)[\Dn,(\ad H)^p\Up]G_T
       =\big([z^{-p}]\Phi_T(z)\big)G_T,\qquad p\ge1 .
\end{equation}
The left side is polynomial in the weights as an operator. Since $g(\infty)=1$, taking the formal logarithm gives the eigenvalues
\begin{equation}\label{2.5}
 p[z^{-p}]\log\Phi_T(z)
 =(1-r^p)\sum_\alpha u_\alpha^p+
        \left(\sum_{\tau\in\{q,s,r\}}(\tau^p-\tau^{-p})\right)C_p(T).
\end{equation}
The multiplier of $C_p$ is nonzero in $\Q(q,t)$. This proves the first assertion by taking the logarithm of the series with constant term one and coefficients \eqref{2.4}. Commutation is a polynomial identity.

For the pole bound, build a tuple by filling the layers in order. Use just the first $\alpha$ alphabets while adding $b$ in layer $\alpha$. Empty layers appended afterwards leave the eigenvector unchanged by \eqref{2.1}. The last-layer coefficient in \eqref{2.3} has no factors from other alphabets. Consequently
\begin{equation}\label{2.6}
 G_{T+b}=\frac{1}{\psi_{\lambda^\alpha}(b)}
    \prod_{c\ne b}\frac{H-C_1(T+c)}{x_b-x_c}\ \Up G_T ,
\end{equation}
where $c$ ranges over the other possible additions in those alphabets. The differences in the denominators have the asserted form. The ordinary transition matrices have binomial denominators by the Macdonald tableau formula and unitriangular inversion~\cite{Mac}. Unitriangular inversion also gives the assertion for $G_T^\vee$.
\end{proof}

\subsection{Equality of spectra}

Sysoeva and Bykov~\cite{SSB} grouped pairs of translated diagrams by their occupation numbers to study cancellation of poles in instanton sums. See also~\cite{BBST} for the relation with filtrations. For the shifts considered there, a region which can be assigned to either diagram corresponds to the strip between two successive meetings of the boundaries. The two assignments give the two signs of an excursion. We use the same grouping to separate the contributions of the individual eigenvectors.

For a fixed pair as in \eqref{1.2} let $n_1(d),n_2(d)$ count its marks at sites at least $d$ in \eqref{1.3}, including double marks once in each set. Put
\begin{equation}\label{2.7}
 h(d)=m+n_1(d)-n_2(d),\qquad
 i_1(d)=\max(0,-d),\qquad i_2(d)=\max(0,a-d).
\end{equation}
Then $h(d)$ is the height after reading all sites at least $d$. If the common scale $u_\alpha$ is factored out, the coefficient of $q^d$ in the pair's contribution to $C_1$ is
\begin{equation}\label{2.8}
 \sum_{k=i_1(d)}^{n_1(d)-1}r^{-k}
       +\sum_{k=i_2(d)}^{n_2(d)-1}r^{m-k}.
\end{equation}
Indeed the last box of content $d$ in the first diagram is in row $n_1(d)$ if this exceeds $i_1(d)$. The second diagram has content shifted by $a$.

\begin{lemma}\label{4}
Equality of $C_1$ at \eqref{1.2} is equivalent to equality of the whole multiset of box weights. In a fibre all unpaired partitions and all site multiplicities are fixed. Every tuple in the fibre is obtained by independently choosing the sign of each complete excursion.
\end{lemma}
\begin{proof}
The independent scales separate the pairs and the individual unpaired layers. Multiplication of \eqref{2.8} by $1-r^{-1}$ shows that it determines, and is determined by, the unordered pair
\[
 \{ n_1(d),\,n_2(d)-m\}.
\]
Its sum at consecutive cuts gives the multiplicity of each site, and its difference up to sign fixes $|h(d)|$. Equivalently \eqref{2.8} records all multiplicities of Laurent monomials, proving the multiset assertion. Between consecutive visits to zero one may choose either sign, and outside the first and last visits the initial and final heights fix the signs. Without a visit the whole sign is fixed. Every reflection of a complete excursion preserves the number of marks of each colour. A finite truncation far below all singly marked sites has the same number of marks of each colour as before. Sorting the marks of each colour and subtracting the vacuum positions reconstructs partitions, since a strictly decreasing sequence with the prescribed eventual tail gives weakly decreasing nonnegative parts. The multiset equality also preserves total degree.
\end{proof}
\section{Splitting a fibre by the moments}

Let the disjoint pairs be indexed by $c$. In the second weight of pair $c$ insert a factor $1+z_c$ in \eqref{1.2}. Work over the local ring $\rr=\kk[\bZ]_{(\bZ)}$ at all $z_c=0$, with $\kk$ as in theorem~\ref{1}. For a fixed fibre let $\mP$ be the sum of the generic spectral projectors labelled by its members. This sum is regular over $\rr$. Indeed factor the characteristic polynomial of $H$ into the monic products for the fibre and its complement. Their resultant is a unit at zero. The polynomial equal to one modulo the first factor and zero modulo the second yields $\mP$ by substitution. Its image $\cV$ is free of rank $2^b$, since it is a direct summand of a finite free module over a local ring. Equivalently, choose independent columns of the specialized projection and use a minor which is a unit. The complementary summand has a similar basis. Reduction modulo $(\bZ)$ gives the full generalized eigenspace. We restrict all operators of this section to $\cV$.

Label the excursions by $i=1,\ldots,b$, and let $c(i)$ be the pair containing $i$. Write $\sigma_i=1$ for positive orientation, $\sigma_i=0$ for negative orientation. Let $T_0$ be the label with all orientations negative. In an excursion of pair $(\alpha,\beta)$, at a cut of nonzero height put
\[
 l_d=\min(n_1(d),n_2(d)-m),\qquad
 u_d'=\max(n_1(d),n_2(d)-m).
\]
Changing the sign from negative to positive shifts precisely the following box weights from the second to the first layer at zero detuning,
\begin{equation}\label{3.1}
 S_i=\big\{u_\alpha q^d r^{-k}:
       \text{$d$ a cut inside excursion $i$},\quad l_d\le k<u_d'\big\}.
\end{equation}
This follows from \eqref{2.8}. Cuts with no step are counted at their own integer positions. Each $S_i$ is nonempty, there are no repetitions within any set, and the sets are disjoint. In one pair the ranges of $d$ are disjoint. Different pairs have independent scales. With
\begin{equation}\label{3.2}
 c_{pi}=-\sum_{x\in S_i}x^p,\qquad
 f_p(z)=\frac{(1+z)^p-1}{z},
\end{equation}
we obtain the exact identity
\begin{equation}\label{3.3}
 C_p(T_\sigma;\bZ)-C_p(T_0;\bZ)
       =\sum_i c_{pi} f_p(z_{c(i)})z_{c(i)}\sigma_i .
\end{equation}

\begin{lemma}\label{5}
On $\cV$ there are commuting operators $Y_i$ regular over $\rr$ with
\begin{align}
 Y_iG_{T_\sigma}&=z_{c(i)}\sigma_i G_{T_\sigma},\qquad
 Y_i^2=z_{c(i)}Y_i,\label{3.4}\\
 H_p&= C_p(T_0;\bZ) I+\sum_i c_{pi}f_p(z_{c(i)})Y_i .
 \label{3.5}
\end{align}
The spectral projector $\mP_\sigma=G_{T_\sigma}G_{T_\sigma}^\vee$ is given on $\cV$ by
\begin{equation}\label{3.6}
 \mP_\sigma=
 \prod_{\sigma_i=1}\frac{Y_i}{z_{c(i)}}
 \prod_{\sigma_i=0}\frac{z_{c(i)}I-Y_i}{z_{c(i)}} .
\end{equation}
On the full space the same expression is composed with $\mP$.
\end{lemma}
\begin{proof}
For $s_0=\sum_i |S_i|\le n$ take rows $1\le p\le s_0$. At zero the matrix $(c_{pi} f_p(z_{c(i)}))$ has columns $-p\sum_{x\in S_i}x^p$. Divide the rows by $-p$. The resulting matrix is the Vandermonde matrix on the nonzero distinct elements of the union, with each column first multiplied by its argument, applied to disjoint nonzero indicator columns. It has rank $b$. Choose a $b$-row minor which is a unit. Invert this minor over $\rr$ on the corresponding operators $H_p-C_p(T_0;\bZ)I$. Lemma~\ref{3} proves regularity. On the generic eigenbasis \eqref{3.3} proves \eqref{3.4} and \eqref{3.5}. The projector formula follows by testing that same basis. When $b=0$ the product is the identity on the fibre.
\end{proof}

Write $w$ for the restriction $z_c=w$ for all pairs. Along this line the pole order of $\mP_\sigma$ is at most $b$. Both $G_{T_\sigma}$ and $G_{T_\sigma}^\vee$ have a distinguished unit coordinate. The pole order of their outer product is the sum of their separate orders, since the entry at a pair of coordinates of largest order is their product. A lower bound of $b$ will thus identify the order of the projector. By \eqref{3.6} it will also show that
\begin{equation}\label{3.7}
 Y_1(0)\cdots Y_b(0)\ne0 .
\end{equation}
We prove this lower bound by a deformation for which the first-order eigenvectors factor into two-colour matrices.
\section{A two-colour calculation at the Schur point}

\subsection{Restriction to a common occupation pattern}

Keep $q$ and the independent scales fixed. Use formal parameters $\eps,v$ and set
\begin{equation}\label{4.1}
 r=e^\eps,\qquad u_\beta/u_\alpha=q^a e^{\eps\theta},
       \qquad \theta=m+v
\end{equation}
in each pair. Thus $z_c=e^{\eps v}-1$ for every $c$. The moving product Macdonald basis is regular and invertible at $\eps=0$ and specializes to products of Schur functions. In this basis $H$ is diagonal at zero. A common zeroth-order eigenvalue fixes the unpaired partitions and the multiplicities of all sites in each pair. Indeed \eqref{2.8} at $r=1$ records $n_1(d)+n_2(d)$ up to the vacuum subtraction. Consecutive differences give the site multiplicities. The corresponding zeroth-order eigenspace may contain several fibres of lemma~\ref{4}.

For any pair let $k$ be the number of singly marked sites. Identify their colour assignments with words of length $k$ in $+,-$, in decreasing site order, with the first colour denoted by $+$. The counts of the two letters are fixed. On one letter let $E$ send $-$ to $+$ and annihilate $+$, let $F=E^{\mathsf t}$ and put $D=[E,F]$. For a subset $I$ of positions use $E_I,F_I,D_I$ for the sums over $I$. For a prefix of length $j$ write
\begin{equation}\label{4.2}
 B_j(\theta)=-\tfrac14(\theta+D_{[1,j]})^2+
                         E_{[1,j]}F_{[j+1,k]},\qquad 0\le j\le k .
\end{equation}
The diagonal of $B_j$ on a word $T$ is $-(\theta+d_j(T))^2/4$, where $d_j(T)$ is the number of pluses minus the number of minuses in that prefix.

\begin{lemma}\label{6}
Up to a scalar and a diagonal change of signs, the first derivative of $H$ restricted on both sides to one zeroth-order eigenspace is the sum over pairs of
\begin{equation}\label{4.3}
 u_\alpha\sum_d q^d B_{j(d)}(\theta),
\end{equation}
where $j(d)$ counts the singly marked sites at least $d$. Each pair acts on its own word. The sum can be restricted to a finite interval containing all sites that vary and all cuts with boxes.
\end{lemma}
\begin{proof}
Differentiate \eqref{2.8} with $m$ in the second exponent replaced by $\theta$. At each cut the part depending on the assignment is
\[
 -\tfrac12 n_1(n_1-1)-\tfrac12 n_2(n_2-1)+\theta n_2
   =-\tfrac14(\theta+n_1-n_2)^2+\text{a common term},
\]
since $n_1+n_2$ is fixed. Double marks cancel from $n_1-n_2$.

Let $H^{(\beta)}$ be the one-layer Hamiltonian with unit weight. The term linear in an earlier alphabet $\alpha$ in \eqref{2.1} is
\begin{equation}\label{4.4}
 u_\beta\sum_{\ell\ge1}(1-r^\ell)p_{\alpha,\ell}
                       [\partial_{\beta,\ell},H^{(\beta)}].
\end{equation}
This follows by differentiating the creation exponential with respect to $p_{\beta,\ell}$. Terms with two earlier factors vanish to second order. At zero $\ell\partial_{\beta,\ell}$ removes a ribbon, and $p_{\alpha,\ell}$ adds one, with the two Murnaghan--Nakayama signs~\cite{Mac}. The commutator contributes the sum of the weights in the removed ribbon and the derivative of $1-r^\ell$ supplies the minus sign and the factor $\ell$. A ribbon of length $\ell$ moves a mark between sites $x<y$ with $y-x=\ell$. Its contents run through $x<d\le y$ in the shifted coordinates. Its sign is $(-1)$ to the number of intervening marks of that colour, by the row description of the ribbon. Preservation of the zeroth-order eigenvalue requires the two intervals of contents to agree, since the scales are independent and $q$ is an indeterminate. Thus the two layers are a designated pair and the move changes $-,+$ at the larger and smaller sites into $+,-$.

If the positions of the two letters are $i<l$, the coefficient has sign $-(-1)^{l-i-1}=(-1)^{l-i}$ since double marks contribute twice. Multiplying a word by $(-1)$ to the sum of the positions of its pluses removes all these signs. This change is made separately in each pair. Every intervening cut contributes $u_\alpha q^d$ to that entry, as in \eqref{4.3}.
\end{proof}

\subsection{Triangular eigenvectors for all cuts}

For this calculation allow all words with the standard orthonormal word basis. Let $W_\theta(T)$ and $L_\theta(T)$ be the right and transposed left vectors of a word, starting with the scalar one for the empty word. Write $F_{\rm s},E_{\rm s}$ for the total lowering and raising operators on a suffix. In concatenations $|+\rangle V$ denotes $|+\rangle\otimes V$, and similarly for $|-\rangle$.

\begin{proposition}\label{7}
The matrices with columns given by the following recursion are inverse transposes. For generic $\theta$ they diagonalize all the $B_j(\theta)$ on the right and on the left respectively.
\begin{align}
 W_\theta(+T)&=|+\rangle W_{\theta+1}(T),\notag\\
 W_\theta(-T)&=|-\rangle W_{\theta-1}(T)
           +\theta^{-1}|+\rangle F_{\rm s} W_{\theta-1}(T),\label{4.5}\\
 L_\theta(-T)&=|-\rangle L_{\theta-1}(T),\notag\\
 L_\theta(+T)&=|+\rangle L_{\theta+1}(T)
           -\theta^{-1}|-\rangle E_{\rm s} L_{\theta+1}(T).
 \label{4.6}
\end{align}
The eigenvalues are the diagonal entries of \eqref{4.2}. The vectors preserve total weight and are monic. As $\theta\to m$ the pole orders of $W_\theta(T)$ and $L_\theta(T)$ are at least $b_-(T)$ and $b_+(T)$ respectively.
\end{proposition}
\begin{proof}
Order by the first letter with $+$ first. For $j\ge1$ let $I$ be the first $j-1$ positions of the suffix and $J$ its complement. The matrix of $B_j$ has diagonal blocks $B_{j-1}(\theta+1),B_{j-1}(\theta-1)$ on the suffix and upper-right block $F_J$. One has
\begin{equation}\label{4.7}
 F_{\rm s} B_{j-1}(\theta-1)-B_{j-1}(\theta+1)F_{\rm s}
       =\theta F_J .
\end{equation}
Indeed $F_I$ lowers $D_I$ by two. The diagonal contribution from $F_J$ is $(\theta+D_I)F_J$ and $[F_{\rm s},E_I F_J]=-D_I F_J$. Consequently conjugation of the block diagonal matrix by the upper unitriangular matrix with upper-right block $F_{\rm s}/\theta$ gives $B_j$. For $j=0$ the assertion is scalar. Induction gives \eqref{4.5}, and inverse transposition gives \eqref{4.6}. The columns are monic by the first-letter recursion.

A coefficient of $W_\theta(T)$ at a word $S$ of the same weight can be read from left to right. Put $h_i=\theta+d_{i-1}(T)$ and let $k_i$ be the excess of pluses in $S$ over $T$ strictly before position $i$. A negative prefix excess gives zero. Otherwise multiply one factor at each position according to
\begin{equation}\label{4.8}
 \begin{array}{c|cc}
 & S_i=+&S_i=-\\ \hline
 T_i=+&1& k_i\\[1pt]
 T_i=-&1/h_i& 1+k_i/h_i .
 \end{array}
\end{equation}
In fact at that step one evaluates $F^{k_i}$ on the remaining vector. The part acting on its first letter can occur only once and then carries coefficient $k_i$. This proves the table by \eqref{4.5}. For $L_\theta$ interchange $+$ and $-$ and replace $\theta$ by $-\theta$.

Take $S$ obtained by reflecting every negative complete excursion of $T$ and leaving all other steps unchanged. Outside these excursions the prefix excess is zero and all factors are one as rational functions. Inside a reflected excursion every step changes colour. A downward step of $T$ contributes $1/h_i$, with a simple pole exactly at the initial step. An upward step contributes $k_i=-(m+d_{i-1}(T))>0$. No other factor vanishes there. This gives a pole of order $b_-(T)$. The interchanged calculation for $L_\theta$ uses the positive excursions.
\end{proof}

\subsection{Transfer of the lower bound}

\begin{lemma}\label{8}
For the common detuning $z_c=w$ the pole orders at $w=0$ of $G_T,G_T^\vee$ are exactly the sums of $b_-,b_+$ over the pairs. In particular \eqref{3.7} holds.
\end{lemma}

\begin{proof}
First take the limit in \eqref{4.1} with generic $v$. At $\eps=0$ split off the common zeroth-order eigenspace by the regular projector construction of section~3. In the basis given by projecting the corresponding product basis columns, the matrix on the summand is
\[
 C^{(0)} I+\eps B+O(\eps^2)
\]
over $\kk_0[[\eps,v]]$, where $\kk_0$ contains $q$ and the independent scales and $B$ is the restriction in lemma~\ref{6}. First-order changes of basis have no effect on this restriction since the leading operator there is scalar. For generic $v$ the first-order spectrum is simple. Indeed the coefficient of $v$ in the first-order eigenvalue records at every cut the second count up to a fixed subtraction, by independence of the scales and powers of $q$. With the total multiplicities fixed this recovers the entire word in each pair. The spectral projectors therefore have limits at $\eps=0$ given by proposition~\ref{7}, up to the signs in lemma~\ref{6}. The monic vector and dual row are the column and row of the projector at its own label. This follows from unitriangularity. Thus they tend to the tensor products of the indicated right and dual vectors, extended by zero outside the zeroth-order eigenspace.

We justify using the pole of this limit for a lower bound before taking the limit. Subtract $C^{(0)}I$ on the projected space and divide by $\eps$. The resulting matrix is regular in $(\eps,v)$. A difference of its eigenvalues at two labels in different fibres of lemma~\ref{4} is a unit at $(0,0)$, since some squared height in \eqref{4.2} differs. For distinct labels in the same fibre the difference vanishes identically at $v=0$, by \eqref{2.8}. Its first derivative in $v$ at $(0,0)$ is nonzero by the preceding recovery from the second counts. Thus the difference is $v$ times a unit. The Lagrange projector formula, with the regular basis change to the full space, has entries in
\begin{equation}\label{4.9}
 \kk_0[[\eps,v]][v^{-1}] .
\end{equation}
Specializing $\eps=0$ can only decrease the pole order in $v$. For generic $\eps$, $w=e^{\eps v}-1$ is a uniformizer in $v$ over $\kk_0((\eps))$, and substitution $r=e^\eps$ embeds the parameter field into that Laurent series field. Hence the original orders in $w$ are at least the two sums found in proposition~\ref{7}.

These sums add to $b$. The upper bound after \eqref{3.6} proves equality for each vector. The coefficient of $w^{-b}$ in the projector is, up to sign, the product in \eqref{3.7} composed with the projection onto the fibre. This proves its nonvanishing.
\end{proof}
\section{The local algebra and the least denominator}

\subsection{The regular representation}

Choose a vector $e$ in the specialized fibre with $Y_1(0)\cdots Y_b(0)e\ne0$. The $2^b$ vectors
\begin{equation}\label{5.1}
 \prod_{i\in I}Y_i(0)e,\qquad I\subseteq\{1,\ldots,b\},
\end{equation}
are independent. In a proposed relation choose a set $I$ minimal by inclusion with nonzero coefficient. Multiplication by the product on its complement kills every other term by \eqref{3.4}. The surviving term contradicts the choice of $e$. Since the dimension is $2^b$, this proves the regular representation in theorem~\ref{1}. In fact after any lift of $e$ to $\cV$ the analogous vectors form a basis over $\rr$, since their determinant is a unit. Thus even before specialization the moment algebra on $\cV$ acts by its regular representation with presentation
\begin{equation}\label{5.2}
 \rr[Y_1,\ldots,Y_b]/(Y_i^2-z_{c(i)}Y_i:1\le i\le b).
\end{equation}
The equality with the moment algebra follows in both directions from lemma~\ref{5}.

At zero each $c_{1i}$ is a nonzero sum with one sign of Laurent monomials. Rescale the generators by these coefficients. On the tensor product of $b$ copies of $\kk[y]/(y^2)$, multiplication by $\sum_i y_i$ is the total raising operator on $b$ copies of the standard two-dimensional $\mathfrak{sl}_2$ module. The weight $-b+2j$ has dimension $\binom bj$. Successive subtraction up to the middle weight gives $\binom bj-\binom b{j-1}$ irreducibles of dimension $b+1-2j$, each with one Jordan block~\cite{FH}. The common kernel of the $y_i$ is the line spanned by their product. This completes the proof of theorem~\ref{1}, including the case $b=0$.

The integral basis also describes the merger of the eigenlines. Along $z_c=w$ the columns
\begin{equation}\label{5.3}
 e_\sigma=\prod_{\sigma_i=1}Y_i
                 \prod_{\sigma_i=0}(Y_i-wI)e
\end{equation}
are eigenvectors of all moments by \eqref{3.4}. They have a common nonzero value at zero. Their matrix in the lifted basis \eqref{5.1} is a tensor product of $b$ copies of
$\left(\begin{smallmatrix}-w&0\\1&1\end{smallmatrix}\right)$.
Elementary row and column operations give the diagonal $1,w$ for each factor. Thus the elementary divisors of the lattice spanned by these columns have exponents $j$ with multiplicities $\binom bj$ for $0\le j\le b$. The same holds for the monic columns after multiplying by $w^{\sum b_-}$, since by lemma~\ref{8} they too are regular with nonzero reduction, and two such vectors on the same generic eigenline differ by a unit. Here and in \eqref{5.3} a generic eigenline refers to a joint eigenline.

\begin{corollary}\label{9}
For $L=2$ at \eqref{1.2} the largest Jordan block in degree $n$ has size
\begin{equation}\label{5.4}
 1+\max\left(\{0\}\cup
 \left\{b\ge1:\ (2b+|m|+|m-a|)^2\le4n+a^2\right\}\right)
\end{equation}
where $b$ ranges over integers. For equal weights the size is $1+\lfloor\sqrt n\rfloor$. For $u_2/u_1=r$ it is $\max(1,\lfloor\sqrt n\rfloor)$.
\end{corollary}
\begin{proof}
For a walk with $b\ge1$ complete excursions, the number $k$ of singly occupied sites is at least $2b+|m|+|m-a|$. Truncate at $-N$ sufficiently far to the left, leaving $N$ and $N+a$ marks. There are $N+(a-k)/2$ double sites. The sum of the occupied positions, counted with multiplicities, is smallest when the double sites are packed on the left, followed immediately by the $k$ single sites. Relative to the two packed vacuum lists $[-N,-1]$ and $[-N,a-1]$, the difference of the sums is $(k^2-a^2)/4$ by the arithmetic progression formula. This difference is the minimum total degree. Take a shortest walk from $m$ to zero, $b$ two-step excursions and a shortest walk from zero to $m-a$. The numbers of marks agree with the truncation, so the packed configuration realizes the lower bound. Moving the largest single site further to the right adds any desired number of boxes while preserving the walk. This proves the assertion by theorem~\ref{1}.
\end{proof}

For equal weights the two partitions $(3,2,1)$ and $(2,1)$ give the alternating word $+-+-+-$, with $b=3$ in degree nine. At $u_2/u_1=r$ a two-element fibre first occurs in degree four. It consists of $((1),(2,1))$ and $(\emp,(2,2))$. Reversing the order of the layers in this example leads to a different phenomenon. The nested label $((2,1),(1))$ has no complete excursion. Its word at the Schur point is $+-+-$. In \eqref{4.8} the word $++--$ acquires coefficient $1/(1+\theta)$, with a minus sign on undoing the sign change. At $\theta=1$ this gives
\begin{equation}\label{5.5}
 G_{((2,1),(1))}\ \longrightarrow\
 s_{(2,1)}(X_1)s_{(1)}(X_2)-\tfrac12 s_{(2,2)}(X_1)
\end{equation}
as in~\cite{MacComp}. Here the limit along $\theta=1$ is allowed by \eqref{4.9} and absence of poles in $v$ at generic $\eps$. The Jordan block at generic $q,t$ lies outside the nested labels.

\subsection{Removal of the redundant Nekrasov factors}

To prove theorem~\ref{2} use just one pair in lemma~\ref{8}, treating all other weights as independent scales. This computes the valuation at the generic point of each possible irreducible spectral divisor. Lemma~\ref{3} excludes other divisors. The Laurent polynomial ring is factorial, so the separate valuations prove \eqref{1.6} and its dual. Finiteness also follows from corollary~\ref{9} applied to the total size of the two partitions.

\begin{proposition}\label{10}
The factor contributed by the pair $\lambda,\mu$ in \eqref{1.6} is \eqref{1.8}. For the dual use the same formula with $\lambda,\mu$ interchanged and $U$ replaced by $U^{-1}$.
\end{proposition}
\begin{proof}
Put $A=a-m$, so that $q^a r^m=q^A t^m$. The multiplicity of $1-q^A t^m/U$ in $N_{\lambda\mu}(q/(tU))$ is determined by either of the following two lists,
\begin{align}
 A=\lambda_i-j+1,\quad m=\mu'_j-i
       &\qquad ((i,j)\in\lambda),\label{5.6}\\
 A=j-\mu_i,\quad m=i-1-\lambda'_j
       &\qquad ((i,j)\in\mu).\label{5.7}
\end{align}
The first applies for $A>0$ and the second for $A\le0$.

The vacant sites for a partition $\nu$ are $j-1-\nu'_j$ for $j\ge1$. Indeed these numbers are strictly increasing and fill the gaps between the consecutive occupied sites $\nu_i-i$, including the unbounded gap on the right. At such a vacant site the number of marks above it is $\nu'_j$. If $A>0$, \eqref{5.6} matches the first mark at $d=\lambda_i-i$ to the second vacancy at $d=j-1-\mu'_j+a$. At this cut $n_1=i$ and $n_2=\mu'_j$, so this is an up step arriving at zero. Conversely the vacancy associated with such an arrival gives $j=\lambda_i+1-A$, which lies in the row for $A>0$. Thus all these arrivals are counted. They are the ends of negative complete excursions, with one additional arrival if the initial height is negative and the walk visits zero.

If $A\le0$, \eqref{5.7} matches the second mark at $d=\mu_i-i+a$ to the first vacancy at $d=j-1-\lambda'_j$. This is a down step from zero to $-1$. Conversely the corresponding vacancy has $j=\mu_i+A$ and belongs to the indicated row. Since the walk ends at $m-a=-A\ge0$, every such start belongs to a negative complete excursion.

The additional arrival in the first case requires $m=-B<0$. Starting at $-B$ the walk reaches zero exactly if $n_1(d)-n_2(d)\ge B$ at some cut. Equivalently there are $i\ge1$ and an integer $d$ with
\[
 \lambda_{i+B-1}-(i+B-1)\ge d>\mu_i-i+a .
\]
For the forward direction take $i=n_2(d)+1$. For the reverse direction these inequalities imply $n_1(d)\ge i+B-1$ and $n_2(d)\le i-1$. Such a cut exists exactly when $\lambda_{i+B-1}-\mu_i\ge A$ for some $i$. This proves the cancellation range in \eqref{1.8}. Interchanging the layers translates all sites by $-a$ and negates the walk with initial height $-m$, proving the dual formula.
\end{proof}

For instance, if $\mu=\emp$, every factor in the numerator of \eqref{1.8} cancels. For $\lambda=(2,1),\mu=(1)$ there are two factors $1-q/(tU)$ before cancellation. One survives. Its pole at $U=r^{-1}$ accounts for the denominator $1+\theta$ in the preceding Schur calculation.

\begin{corollary}\label{11}
At $u_\alpha=r^{\alpha-1}$ the monic right vector is regular in the local ring of the simultaneous specialization if and only if \eqref{1.9} holds.
\end{corollary}
\begin{proof}
The reduced common denominator detects regularity even at intersections. A factor vanishing at the point and surviving in one coordinate cannot become a unit in the local ring. For a pair $\alpha<\beta$ one has $a=0$, $m=\beta-\alpha>0$. Both endpoints are positive. There is no negative excursion precisely when $n_2(d)\le n_1(d)+m$ for all $d$. Comparing the sorted sites gives $\lambda^\beta_{i+m}\le\lambda^\alpha_i+m$ for every $i\ge1$. The adjacent cases give \eqref{1.9} and imply all the others by iteration.
\end{proof}

One can also read off the pole orders from the local lattices of~\cite{ResComp}. At a generic point of a single divisor let $\Delta$ be a local parameter. In the right integral form let $\varepsilon$ be one if a factor is removed at this divisor in \eqref{1.8} and zero otherwise. The face conditions of~\cite{ResComp} give the ideal $(\Delta^\varepsilon)$ on projecting the lattice of evaluations on the integral columns to any one vertex. Indeed the vertex condition gives divisibility and the constant tuple $\Delta^\varepsilon$ attains it. The leading coefficient of the column has order $b_-+\varepsilon$ by the count in proposition~\ref{10}. Dividing gives valuation $-b_-$ for the monic column. Reversing the layers gives $-b_+$ for the dual row, since ordinary norms are units at a spectral divisor. This comparison uses the lattice before reduction.

\subsection{Comparison with the two-layer specialization}

Put $U=u_2/u_1$ and $s=t^{-1}$. Kononov and Morozov~\cite{KM} proposed a product formula for the monic function with
\[
 p_{1,k}=\frac{1}{1-t^{-k}},\qquad p_{2,k}=0,\qquad k\ge1 .
\]
Their spectral variable is $U^{-1}$. Zenkevich~\cite{ZenTop} derived a more general specialization from a Selberg average. We compare the spectral part of the proposed product with \eqref{1.8}. Only the product side is needed for this comparison.

Write $F_\lambda=\sum_{(i,j)\in\lambda}q^{j-1}s^{i-1}$ and let a bar invert $q,s$. For a sum of monomials with integer coefficients, the plethystic exponential sends $\sum_w c_w w$ to $\prod_w(1-w)^{-c_w}$. The part of the plethystic logarithm in~\cite{KM} involving the spectral variable is
\[
 U^{-1}\big(1-(1-q)(1-s)F_\lambda\big)\overline{F_\mu}.
\]
Indeed their character $\bar\nu^{**}_\lambda$ is $F_\lambda$ and $\nu^{**}_\mu$ is $\overline{F_\mu}$. To take the exponential, use the instanton character identity~\cite{NYS}
\begin{align*}
 &\sum_{(i,j)\in\lambda}q^{\lambda_i-j+1}s^{i-\mu'_j}
 +\sum_{(i,j)\in\mu}q^{j-\mu_i}s^{\lambda'_j-i+1}\\
 &\hspace{12mm}=qsF_\lambda+\overline{F_\mu}
          -(1-q)(1-s)F_\lambda\overline{F_\mu}.
\end{align*}
The left side lists the monomials $w$ in the factors $1-w/U$ of $N_{\lambda\mu}(qs/U)$. Subtract the identity for $(\lambda,\emp)$ and divide by $U$. Taking the plethystic exponential gives the spectral part of the proposed product,
\[
 \frac{N_{\lambda\emp}(qs/U)}{N_{\lambda\mu}(qs/U)}
 =\frac{\displaystyle\prod_{(B,A)\in\lambda}(1-q^At^{-B}/U)}
        {N_{\lambda\mu}(qs/U)} .
\]
The numerator is square-free. A denominator factor with $A,B>0$ comes from \eqref{5.6} with $i=B+\mu'_j$ and $\lambda_i=A+j-1$. Thus $\lambda_B\ge A$ and exactly one copy cancels. By the arrival criterion in the proof of proposition~\ref{10}, such a factor occurs precisely for $1\le A\le k_B(\lambda,\mu)$. No factor with either index nonpositive cancels. The reduced denominator of the product is therefore \eqref{1.8}.

Since the evaluation of the power sums is independent of $U$, the proposed identity would give the sharp lower bound for the right column at level two. The upper bound for all coordinates and the separation of the two dual orders follow from sections~3 and~4 without assuming the identity.

\section{The additive limit}

The generic degeneration to generalized Jack polynomials was studied in~\cite{OJack}. Fixed point normalizations and their Schur expansions were obtained in~\cite{SmiF}. For two partitions, polynomial dependence on the momentum in a Heisenberg--Virasoro descendant basis was established in~\cite{AFLT}. We keep the monic normalization and track the multiplicity of every spectral factor through the degeneration.

For independent $Q,R$ and initially independent weights $x_\alpha$, put
\begin{equation}\label{6.1}
 q=e^{\delta Q},\qquad r=e^{\delta R},\qquad
 u_\alpha=e^{\delta x_\alpha},\qquad
 c_{\alpha,i,j}=x_\alpha+(j-i)Q+(1-i)R .
\end{equation}
On degree $n$ set $H_0=nI$. Write $J_T,J_T^\vee$ for the limits of the monic columns and dual rows, in the moving product basis whose individual factors tend to the monic Jack functions with parameter $Q/(Q+R)$~\cite{Mac,OJack}. The additive operators are
\begin{equation}\label{6.2}
 K_p=\lim_{\delta\to0}\delta^{-p}\sum_{l=0}^p
       (-1)^{p-l}\binom pl H_l,\qquad
 K_pJ_T=\left(\sum_{(\alpha,i,j)\in T}c_{\alpha,i,j}^p\right)J_T,
       \quad p\ge1 .
\end{equation}
In particular $K_1$ is the coefficient of $\delta$ in $H$. In the original power sums the expansion of \eqref{2.1} gives
\begin{align*}
 K_1={}&\sum_{\alpha,k}
   \big(kx_\alpha-\tfrac12 R k(k-1)\big)p_{\alpha,k}\partial_{\alpha,k}
       -R\sum_{\alpha<\beta}\sum_k k^2p_{\alpha,k}\partial_{\beta,k}\\
 &+\tfrac12\sum_{\alpha,k,l}
     \left((Q+R)(k+l)p_{\alpha,k}p_{\alpha,l}\partial_{\alpha,k+l}
             +Q k l p_{\alpha,k+l}\partial_{\alpha,k}\partial_{\alpha,l}\right)
\end{align*}
where all mode indices are positive. The first line comes from a single creation and a single derivative. The two terms in the second line have three factors from the exponentials.
Dependence on the full list in \eqref{6.2} matters here, since distinct partitions even in a single layer can have the same sum of contents.

\begin{theorem}\label{12}
The limits just defined exist at independent weights, and the operators $K_p$ are polynomial in the $x_\alpha$ over $\Q(Q,R)$. For disjoint pairs specialized at
\begin{equation}\label{6.3}
 x_\beta-x_\alpha=aQ+mR
\end{equation}
with the other scales independent, group the tuples by the multiset of additive contents. On each resulting joint generalized eigenspace the algebra of the $K_p$ is the regular representation \eqref{1.4}, with $\kk$ now the additive parameter field. The Jordan blocks of $K_1$ on it have sizes and multiplicities \eqref{1.5}. For arbitrary level the least spectral denominators of $J_T$ and $J_T^\vee$ are given by theorem~\ref{2} with each factor $1-q^a r^m u_\alpha/u_\beta$ replaced by $x_\beta-x_\alpha-aQ-mR$.
\end{theorem}

\begin{proof}
At $\delta=0$ the constant term in \eqref{2.1} after normalization gives the total degree operator. Indeed a single creation and annihilation of mode $k$ gives $k p_{\alpha,k}\partial_{\alpha,k}$ and every transfer to an earlier alphabet costs another power of $\delta$. Thus $H=nI+O(\delta)$ on degree $n$. In a strict tail comparison at least one layer size differs, so the corresponding first-order diagonal entries differ at independent $x_\alpha$. Triangular substitution gives finite monic columns and dual rows. Their limits are inverse matrices. On each generic label the difference in \eqref{6.2} is the sum of $(e^{\delta c_{\alpha,i,j}}-1)^p/\delta^p$. This proves \eqref{6.2}. Alternatively each matrix entry before taking the limit has a Laurent expansion in $\delta$ with coefficients polynomial in the $x_\alpha$, by lemma~\ref{3} and the ordinary change of basis. Negative powers vanish identically by the generic limit. This proves polynomiality. The binomial bound in lemma~\ref{3} likewise leaves only possible spectral denominators \eqref{6.3} for the columns and rows.

Equality of additive content multisets at \eqref{6.3} is equivalent to equality of the multiplicities of the formal monomials in lemma~\ref{4}, since independent linear forms record the same integer indices. The first $n$ power sums separate different multisets by Newton's identities. A generic linear combination of the $K_p$ therefore splits off each fibre by a regular projector as in section~3. Detune the second weight in pair $c$ by adding $z_c$. Let $\widetilde S_i$ consist of the additive contents corresponding to the distinct monomials of \eqref{3.1}. For a change of sign from negative to positive, the difference in the $p$-th eigenvalue is
\begin{equation}\label{6.4}
 -\sum_{x\in\widetilde S_i}\big((x+z_{c(i)})^p-x^p\big).
\end{equation}
After division by $z_{c(i)}$ the matrix at zero has columns $-p\sum_{x\in\widetilde S_i}x^{p-1}$. These are independent by the same Vandermonde argument, including a possible zero content. The proof of lemma~\ref{5} gives the regular operators $Y_i$ and \eqref{3.6}. For $K_1$ the coefficients of $Y_i$ are $-|\widetilde S_i|\ne0$.

To prove sharpness we verify the interchange of the additive and Schur specializations. In \eqref{6.1} use
\begin{equation}\label{6.5}
 x_\beta-x_\alpha=aQ+(m+v)R
\end{equation}
in each pair and first keep $v$ generic. For a coordinate of a monic column or dual row, the binomial bound of lemma~\ref{3} yields, near $(\delta,R)=(0,0)$, a quotient
\begin{equation}\label{6.6}
 \frac{P(\delta,R)}{\delta^h R^k U(\delta,R)}
\end{equation}
with formal power series over the field of $Q,v$ and the independent remaining weights, and $U$ a unit. In fact any binomial becomes $1-\exp(\delta(A+BR))$ with $A,B$ independent of $\delta,R$. It contributes $\delta$ times a unit if $A\ne0$ and $\delta R$ times a unit otherwise. No denominator vanishes identically for generic $v$. Laurent monomials are units. The additive limit for generic $R$ forces $\delta^h$ to divide $P$. At generic $\delta$ the limit at $R=0$ is the Schur calculation of section~4 with $\eps=\delta R$. To see that genericity is preserved, distinct exponentials of $\delta$ times distinct linear forms in the independent parameters are linearly independent over the rationals by the Vandermonde determinant of their derivatives at zero. Equivalently the substitution into the independent multiplicative scales is injective. The calculation therefore forces $R^k$ to divide $P$. Both factors cancel simultaneously. The two iterated limits agree and the common vectors are those of proposition~\ref{7} with the indicated sign changes.

Finally the only possible additive spectral denominators from lemma~\ref{3} are linear differences of weights and contents. Under \eqref{6.5} each such factor is a unit at $(R,v)=(0,0)$, a power of $R$ times a unit, or a unit times $Rv$. Factors independent of the spectral weights involve no $v$. Regularity at $R=0$ for generic $v$ cancels all pure powers of $R$ after extracting the powers of $v$. Thus specializing $R=0$ cannot increase the pole order at $v=0$, as in \eqref{4.9}. The bounds of proposition~\ref{7} apply to the additive orders, since the common detuning is $Rv$. The upper bound from \eqref{3.6} is their sum. This proves sharpness and nonvanishing of \eqref{3.7}. The regular basis argument of section~5 proves the algebra and Jordan assertions. Taking a single pair with all other weights independent proves the least denominator formula.
\end{proof}
\section{Integral forms in the modified alphabets}

The spectral denominator is only one part of the integral normalization. Let $\Lambda_{\Z}$ be the ring of symmetric functions over the integers. Use the monomial basis in each tensor factor. Write $D_T$ for \eqref{1.6} and set
\begin{equation}\label{7.1}
 c_\lambda(q,t)=\prod_{(i,j)\in\lambda}
       (1-q^{\lambda_i-j}t^{\lambda'_j-i+1}),\qquad
 \widetilde G_T=G_T\left[\frac{X_1}{1-t},\ldots,\frac{X_L}{1-t}\right].
\end{equation}
Brackets indicate plethystic substitution, so $p_{\alpha,k}$ is replaced by $p_{\alpha,k}/(1-t^k)$. We use Laurent variables because the horizontal vertex convention in \eqref{2.1} contains $t/q$ and $t^{-1}$.

\begin{theorem}\label{13}
The least denominator of $\widetilde G_T$ over
$\Z[q^{\pm1},t^{\pm1},u_1^{\pm1},\ldots,u_L^{\pm1}]$, up to units, is
\begin{equation}\label{7.2}
 D_T\prod_\alpha c_{\lambda^\alpha}(q,t).
\end{equation}
In particular multiplication by this scalar gives a vector in the scalar extension of $\Lambda_\Z^{\otimes L}$. The same least denominator works for its coefficients in the product Schur basis.
\end{theorem}

\begin{proof}
Check one prime divisor at a time in the indicated factorial ring. For a divisor involving the weights, invert all nonzero polynomials in $q,t$. The alphabet substitution and ordinary basis change are invertible then. Theorem~\ref{2} gives exactly the factors $D_T$. For the other divisors put
\[
 B_T=\left(\prod_\alpha c_{\lambda^\alpha}(q,t)\right)\widetilde G_T .
\]
Its component of the original layer sizes is the product of the modified ordinary integral forms. This component is integral by the Macdonald integral form theorem~\cite{Mac,Knop,HHL}. We show that no transfer introduces a pole in $B_T$.

First consider a prime integer, or a characteristic-zero residue field in which $q,t$ both have infinite multiplicative order. The matrix of $H$ on the integral monomial basis is regular. For prime integers, the creation part of \eqref{2.1} is a product of generating series of complete symmetric functions and their inverses on scaled alphabets. The derivative exponential substitutes the difference of the two one-letter alphabets $q/z$ and $1/z$ in addition to the original alphabet. These statements follow by applying both sides to the power sums or their complete generating series. They show that the factorials in the exponentials introduce no rational prime denominators. The substitution in \eqref{7.1} is regular and invertible here. For example on a finite alphabet $X$,
\[
 \sum_{j\ge0} h_j[X/(1-t)]v^j
   =\prod_{x\in X}\sum_{j\ge0}
              \frac{(xv)^j}{\prod_{l=1}^j(1-t^l)} ,
\]
by taking logarithms or by the one-letter difference equation. The inverse substitution uses $X-tX$. Thus regularity holds in the modified coordinates as well.

At a prime integer $C_1(T)$ separates all labels since each box in a layer has a distinct monomial with coefficient one. If $r$ also has infinite order in characteristic zero, \eqref{2.4}--\eqref{2.5} give regular $H_p$ for all $p$. Indeed the coefficient of $C_p$ in \eqref{2.5} is $-(1-q^p)(1-s^p)(1-r^p)$. Equality of the first $n$ power sums implies equality of the multisets of weights. The independent $u_\alpha$ then force equality of all layer sizes.

If $r$ has finite order $l$ in characteristic zero while $q,t$ have infinite order, $C_1$ alone separates the labels. In each layer the coefficient of $q^d$ is the single-layer sum in \eqref{2.8}. The indeterminate $q$ stays transcendental over the cyclotomic field. For $l=1$ equality gives all the counts $n_1(d)$. For $l>1$ it gives them modulo $l$. Their successive increments in decreasing cut order are zero or one and they start at zero. Thus even the residues recover the entire partition.

In all these cases a regular combination of the available operators has eigenvalue on $T$ different modulo the divisor from all labels of strictly smaller tail sizes. In characteristic zero choose a linear combination avoiding finitely many proper hyperplanes. Each operator is triangular in the layer sizes with diagonal blocks diagonal in the product Macdonald basis over the fraction field. The direct sum of all strictly smaller layer sizes is invariant, including after the alphabet change. The restriction there of the chosen operator minus the eigenvalue at $T$ has unit determinant, by computing it first over the fraction field as a product of differences. The eigenvector equation therefore solves for all lower components over the local ring from the integral leading component.

It remains to check roots of unity in $q$ or $t$ separately. The modified operator in \eqref{2.1} is regular in characteristic zero even at $q=1$ or $t=1$. In the first exponential $(1-s^k)/(1-t^k)=-t^{-k}$, and the derivative in the second comes with $(q^k-1)(1-t^k)$. Every nonconstant contribution to the constant term contains at least one derivative, cancelling $(1-q)(1-s)$ in the denominator. At $q=1$ the spectrum records all row lengths by powers of $t^{-1}$, and at $t=1$ all column lengths by powers of $q$. The preceding determinant argument applies.

At a nontrivial root of unity in $q$, keep $t$ generic. Use \eqref{2.6}, filling each layer by columns from left to right and each column from top to bottom. The addable weights in one layer are distinct modulo the divisor because their rows differ. For an addition $(i,j)$ the earlier rows in that layer now all have length $j$. The Pieri coefficient is
\begin{equation}\label{7.3}
 \psi_\lambda(i,j)=\prod_{h<i}
       \frac{(1-q t^{i-h-1})(1-t^{i-h+1})}
            {(1-q t^{i-h})(1-t^{i-h})},
\end{equation}
a unit since $q\ne1$. Other layers have independent scales. The recursion makes $G_T$ itself regular, and \eqref{7.1} preserves regularity.

At a nontrivial root of unity in $t$, keep $q$ generic and fill by rows from top to bottom, each from left to right. Distinct addable columns give distinct weights within a layer. Apply \eqref{2.6} in the modified coordinates to the vectors $B_T$. Since the transformed $\Up$ multiplies by $\sum_\alpha p_{\alpha,1}/(1-t)$, the scalar to check is
\begin{align}
 \frac{c_{\lambda+(i,j)}}{(1-t)c_\lambda\psi_\lambda(i,j)}
 &=\prod_{h<i}\frac{1-q^{\lambda_h-j+1}t^{i-h}}
                     {1-q^{\lambda_h-j+1}t^{i-h-1}}
   \prod_{l<j}\frac{1-q^{j-l}t}{1-q^{j-1-l}t} .
 \label{7.4}
\end{align}
The first product comes from the column of the new box after cancelling the Pieri factors. The second uses the absence of lower rows. All denominators are units, including $1-t$ if $l=j-1$. This proves the required regularity at the remaining divisors.

For minimality use the component of the original layer sizes in $\widetilde G_T$. In that component evaluate each $X_\alpha$ at the single letter one. The ordinary principal specialization~\cite{Mac} gives
\begin{equation}\label{7.5}
 \prod_\alpha P_{\lambda^\alpha}[1/(1-t)]
    =\prod_\alpha\frac{t^{\sum_i(i-1)\lambda_i^\alpha}}
                       {c_{\lambda^\alpha}(q,t)} .
\end{equation}
The numerator is a unit, so all hooks with multiplicities are necessary. Together with the exact spectral valuations this proves \eqref{7.2}. The integral change of basis between monomial and Schur functions is unimodular.
\end{proof}

There is also a version polynomial in the spectral weights. Replace each factor of $D_T$ by $u_\beta-q^a r^m u_\alpha$, preserving its multiplicity. In fact at $u_i=0$ with the other weights independent, $C_1$ still determines all the other partitions. The fixed total degree then determines the missing layer size. The determinant argument in the proof of theorem~\ref{13} shows that there is no coordinate pole. The new numerator is therefore polynomial and homogeneous of degree $\sum_{\alpha<\beta,a,m} b_-(\lambda^\alpha,\lambda^\beta;a,m)$ in the spectral weights, by scale invariance. The denominator remains least with this choice of units.

There is a polynomial version for the additive limit. Put $P=Q+R$ in the rest of this section and let $D_T^{\rm add}$ denote the spectral product in theorem~\ref{12}. Here $P$ is a scalar. We write $J_T[p/P]$ for the replacement of every $p_{\alpha,k}$ by $p_{\alpha,k}/P$, independent of $k$.

\begin{corollary}\label{14}
Over $\Z[Q,R,x_1,\ldots,x_L]$ the least denominator of $J_T[p/P]$ is
\begin{equation}\label{7.6}
 D_T^{\rm add}\prod_{\alpha=1}^L
 \prod_{(i,j)\in\lambda^\alpha}
 \big((\lambda_i^\alpha-j)Q+((\lambda^\alpha)'_j-i+1)P\big).
\end{equation}
\end{corollary}
\begin{proof}
In the integral expression of theorem~\ref{13} replace every $X_\alpha$ by $X_\alpha-yX_\alpha$ plethystically, with one new indeterminate $y$. This preserves integrality. Insert \eqref{6.1} and $y=e^\delta$. The ratio $(1-y^k)/(1-t^k)$ tends to $1/P$. If $D_T$ has $l$ factors counted with multiplicity, the expression vanishes through order $n+l-1$ and its coefficient of $\delta^{n+l}$ is $(-1)^n$ times \eqref{7.6} times $J_T[p/P]$. This leading coefficient has integer polynomial entries. Indeed the Laurent polynomial before insertion has an integral Taylor expansion about all variables equal to one. Its homogeneous terms below degree $n+l$ vanish successively, since substitution of $Q,P,x_1,\ldots,x_L,1$ into a homogeneous polynomial is injective in each fixed degree. Hence only the homogeneous term of degree $n+l$ contributes and there are no exponential factorial denominators.

The spectral factors are necessary by theorem~\ref{12}. For the hooks, evaluate the leading component at the single letter one in each alphabet. The ordinary evaluation formula, obtained also by taking the limit of the Macdonald evaluation at $(1-y)/(1-t)$~\cite{Mac}, has the denominator in \eqref{7.6} without $D_T^{\rm add}$ and numerator
\[
 \prod_{\alpha=1}^L\prod_{(i,j)\in\lambda^\alpha}
                         (1+(j-1)Q-(i-1)P).
\]
The numerator has constant term one, so no homogeneous factor of positive degree or rational prime in the hook product cancels. This gives minimality over the integer polynomial ring.
\end{proof}
\section{Conclusion}

The least spectral denominator is obtained by removing one copy of $1-q^At^{-B}/U$ for $1\le A\le k_B(\lambda,\mu)$ from each pair factor in the Nekrasov normalization. The remaining multiplicity at each spectral divisor counts complete excursions below zero. Excursions above zero give the dual order. The Schur calculation detects both orders separately and proves that their sum attains the upper bound from the regular box moments.

In the additive limit distinct content multisets can have the same first moment. Separating them by all the moments and controlling the joint limit in \eqref{6.6} preserves every spectral multiplicity. The resulting linear factors together with the additive hooks in \eqref{7.6} give a least denominator over the integers, including the constant prime factors of the hooks. On the multiplicative side the corresponding minimality statement is \eqref{7.2}.

The divisor calculation applies at arbitrary level. The explicit Jordan decomposition used here requires disjoint resonant pairs. The more general multiplicative action for overlapping resonances is treated in~\cite{ResComp}.

\end{document}